\documentclass[11pt,reqno]{amsart}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{tikz}
\usepackage{url}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Accurate domination in P-coronas and projective planes}, pdfauthor={Dylan Ireland}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\numberwithin{equation}{section}

\newcommand{\PP}{\mathcal P}
\newcommand{\FF}{\mathcal F}
\newcommand{\ZZ}{\mathbb Z}
\newcommand{\ga}{\gamma_{\mathrm a}}
\newcommand{\file}[1]{\texttt{#1}}

\title[Accurate domination in P-coronas]{Accurate domination in P-coronas and projective planes}
\author{Dylan Ireland}
\date{December 2026}

\begin{document}

\begin{abstract}
A dominating set $D$ of a graph is accurate if no set of $|D|$ vertices outside $D$ is dominating, and
$\gamma_{\mathrm a}$ is the smallest size of an accurate dominating set. The P-corona $G\circ\mathcal P$ is built from a
graph $G$ and partitions $\mathcal P$ of the neighborhoods of its vertices. Cyman, Henning and Topp showed that
$\gamma_{\mathrm a}(G\circ\mathcal P)\ge|V_G|$ and asked in 2019 if the difference is bounded by a constant. It is not.
For every symmetric configuration of $n$ points and $n$ lines with $k\ge2$ points on every line, the graph of collinear
points and the partitions given by the lines satisfy $\gamma_{\mathrm a}(G\circ\mathcal P)=n+k$. Projective planes give
the largest possible difference: for graphs $G$ with $n$ vertices it is at most $1/2+\sqrt{n-3/4}$, with equality for
the planes. The Fano plane gives a cubic graph with $28$ vertices and $\gamma_{\mathrm a}=10=|V_G|+3$. The proof is short
and uses weights and a theorem of K\H{o}nig. We also give a formula for $\gamma_{\mathrm a}$ of the coronas in which every
vertex $v$ of $G$ is joined to all vertices of a graph $F_v$ with a universal vertex, which was another problem of the
same paper. It contains a minimum over sets of vertices of $F_v$, and computing its value is NP-hard.
\end{abstract}

\maketitle

\section{Introduction}\label{sec:intro}

\subsection{Accurate domination and P-coronas}

All graphs are finite and simple. For a graph $H$ let $V_H$ be its set of vertices, $N_H(v)$ the set of the neighbors of a
vertex $v$, and $N_H[v]=N_H(v)\cup\{v\}$. A set $D\subseteq V_H$ is \emph{dominating} if every vertex outside $D$ has a
neighbor in $D$. In other words, $D$ meets $N_H[v]$ for every vertex $v$. A dominating set $D$ is \emph{accurate} if no set
of $|D|$ vertices in $V_H\setminus D$ is dominating. The \emph{accurate domination number} $\ga(H)$ is the smallest size of
an accurate dominating set. It was introduced by Kulli and Kattimani \cite{KK}. The set $V_H$ is accurate, so the number
is always defined. We shall use two simple facts.
\begin{itemize}
\item[(F1)] A dominating set that contains $N_H[v]$ for some vertex $v$ is accurate, because no vertex outside of it
dominates $v$.
\item[(F2)] Let $2|D|\le|V_H|$. If there is a dominating set $D'$ with $D'\cap D=\emptyset$ and $|D'|\le|D|$, then $D$ is not
accurate, because we can add vertices outside $D$ to $D'$ until it has $|D|$ elements.
\end{itemize}

Let $G$ be a graph, and for every vertex $v$ let $\PP(v)$ be a partition of the neighborhood $N_G(v)$ into nonempty sets. Let
$\PP=\{\PP(v):v\in V_G\}$. The \emph{P-corona} $G\circ\PP$ has the vertices $(v,1)$ for $v\in V_G$ and $(v,A)$ for $v\in V_G$
and $A\in\PP(v)$. Its edges are
\[
  (v,1)(v,A)\ \text{ for } A\in\PP(v),\qquad\text{and}\qquad (v,A)(u,B)\ \text{ for } uv\in E_G,\ u\in A,\ v\in B.
\]
These graphs were introduced by Dettlaff, Lema\'nska, Topp and \.Zyli\'nski \cite{DLTZ}. If every $\PP(v)$ has only one part,
we get the usual corona, in which a new vertex of degree $1$ is attached to every vertex of $G$. If all parts have only one
element, we get the graph $G$ with every edge subdivided by two new vertices. Figure~\ref{fig:small} shows an example between
these two extremes.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=1.0]
\coordinate (a) at (0,0.6);
\coordinate (b) at (1,2.2);
\coordinate (c) at (2,0.6);
\draw (a)--(b)--(c)--(a);
\fill (a) circle (2pt);
\fill (b) circle (2pt);
\fill (c) circle (2pt);
\node[below] at (a) {$a$};
\node[above] at (b) {$b$};
\node[below] at (c) {$c$};
\coordinate (b1) at (7.5,3.2);
\coordinate (bac) at (7.5,2.3);
\coordinate (ab) at (6.3,1.6);
\coordinate (a1) at (5.3,0.8);
\coordinate (ac) at (6.5,0);
\coordinate (ca) at (8.5,0);
\coordinate (c1) at (9.7,0.8);
\coordinate (cb) at (8.7,1.6);
\draw (b1)--(bac)--(ab)--(a1)--(ac)--(ca)--(c1)--(cb)--(bac);
\draw[fill=black] (a1) circle (2.4pt);
\draw[fill=black] (bac) circle (2.4pt);
\draw[fill=black] (c1) circle (2.4pt);
\draw[fill=white] (b1) circle (2.4pt);
\draw[fill=white] (ab) circle (2.4pt);
\draw[fill=white] (ac) circle (2.4pt);
\draw[fill=white] (ca) circle (2.4pt);
\draw[fill=white] (cb) circle (2.4pt);
\node[right] at (7.6,3.2) {$(b,1)$};
\node[right] at (7.7,2.4) {$(b,\{a,c\})$};
\node[left] at (6.2,1.7) {$(a,\{b\})$};
\node[left] at (5.2,0.8) {$(a,1)$};
\node[below] at (6.4,-0.1) {$(a,\{c\})$};
\node[below] at (8.6,-0.1) {$(c,\{a\})$};
\node[right] at (9.8,0.8) {$(c,1)$};
\node[right] at (8.8,1.7) {$(c,\{b\})$};
\end{tikzpicture}
\caption{A triangle $G$ and its P-corona for $\PP(a)=\{\{b\},\{c\}\}$, $\PP(b)=\{\{a,c\}\}$, $\PP(c)=\{\{a\},\{b\}\}$. The three
black vertices form an accurate dominating set: the other five vertices span a graph with four components, so no three of
them form a dominating set.}\label{fig:small}
\end{figure}

Cyman, Henning and Topp \cite[Theorem 9]{CHT} proved the bounds
\begin{equation}\label{eq:bounds}
  |V_G|\ \le\ \ga(G\circ\PP)\ \le\ |V_G|+\min\Bigl\{\min_{v}|\PP(v)|,\ 1+\min_{A}|A|\Bigr\},
\end{equation}
where $v$ runs through the vertices of $G$ and $A$ through all parts of all $\PP(v)$. Both are easy to see. The sets $N[(v,1)]$
are pairwise disjoint, so every dominating set has at least $|V_G|$ elements. All vertices $(v,1)$ together with the
closed neighborhood of one vertex form an accurate dominating set by (F1), and its size is one of the numbers on the right.
Equality holds on the right if $G$ is a cycle and all parts have one element. Then $G\circ\PP$ is a cycle of length $3|V_G|$, and
its accurate domination number is $|V_G|+2$ \cite[Corollary 12]{CHT}. This is the largest difference that occurs in the
examples of \cite{CHT}. The paper ends with three problems. The last one \cite[Problem 15]{CHT}, which is Problem 3 in the arXiv
version, is the following question.
\begin{quote}
\emph{Is there an integer $c\ge0$ such that $\ga(G\circ\PP)\le|V_G|+c$ for all graphs $G$ and all families $\PP$ of partitions
of the neighborhoods of their vertices?}
\end{quote}

\subsection{Results}\label{sec:results}

We show that there is no such number $c$. The examples come from finite geometry. A \emph{symmetric configuration} $n_k$
consists of $n$ points and $n$ lines, where every line is a set of $k$ points, every point is on $k$ lines, and two different points
are together on at most one line. We refer to \cite{DFGMP} for a survey. A projective plane of order $q$ is a symmetric
configuration with $n=q^2+q+1$ and $k=q+1$. In a plane any two points are on a line. Planes are known for all prime powers $q$.

To a symmetric configuration belongs a graph $G$. Its vertices are the points, and two points are adjacent if there is a line that
contains both of them. For a point $v$ let $\PP(v)$ consist of the $k$ sets $l\setminus\{v\}$, where $l$ is a line through $v$. Two
points are on at most one common line, so for $k\ge2$ this is a partition of $N_G(v)$ into $k$ sets with $k-1$ elements. We call
$G\circ\PP$ the \emph{corona of the configuration}.

\begin{theorem}\label{thm:main}
Let $k\ge2$. For the graph $G$ and the partitions $\PP$ that belong to a symmetric configuration $n_k$ we have
$\ga(G\circ\PP)=n+k=|V_G|+k$.
\end{theorem}

So these pairs attain the upper bound in \eqref{eq:bounds}. For a projective plane of order $q$ the graph $G$ is complete, and we have
$\ga(G\circ\PP)=|V_G|+q+1$. For $k=2$ the configuration is a polygon or a union of polygons, and
the theorem contains the case of the cycles mentioned above. There are configurations for every $k$.

\begin{corollary}\label{cor:answer}
For every $k\ge2$ and every $n\ge2^k-1$ there are a graph $G$ with $n$ vertices and a family $\PP$ of partitions of its neighborhoods
with $\ga(G\circ\PP)=|V_G|+k$.
\end{corollary}

If the number of vertices of $G$ is given, projective planes are best possible. Let $f(n)$ be the largest value of
$\ga(G\circ\PP)-|V_G|$ for all graphs $G$ with $n$ vertices and all families $\PP$.

\begin{corollary}\label{cor:size}
\textup{(a)} We have $f(n)\le\frac12\bigl(1+\sqrt{4n-3}\bigr)$ for every $n\ge1$. Equality holds if $n=q^2+q+1$ and there is a projective
plane of order $q$, and then $f(n)=q+1$.

\textup{(b)} We have $f(n)\ge q+1$ for every prime power $q$ with $2q^2+2q+1\le n$.
\end{corollary}

By (a), (b) and the prime number theorem we have $\limsup f(n)/\sqrt n=1$ and $\liminf f(n)/\sqrt n\ge1/\sqrt2$ for $n\to\infty$. So the
largest possible difference grows like the square root of the number of vertices of $G$.

The smallest projective plane is the Fano plane with $n=7$ and $k=3$, see Figure~\ref{fig:fano}. Its corona is a graph with $28$
vertices of degree $3$, and the accurate domination number is $10=7+3$. By Corollary~\ref{cor:size} there is no example with a
difference of at least $3$ in which $G$ has fewer than $7$ vertices.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=0.92]
\coordinate (p1) at (0,0);
\coordinate (p2) at (4,0);
\coordinate (p3) at (2,3.4641);
\coordinate (p4) at (2,0);
\coordinate (p5) at (3,1.7321);
\coordinate (p0) at (1,1.7321);
\coordinate (p6) at (2,1.1547);
\draw (p1)--(p2)--(p3)--(p1);
\draw (p1)--(p5);
\draw (p2)--(p0);
\draw (p3)--(p4);
\draw (p6) circle (1.1547);
\foreach \p in {0,1,2,3,4,5,6} \fill (p\p) circle (2.4pt);
\node[below left] at (p1) {$1$};
\node[below right] at (p2) {$2$};
\node[above] at (p3) {$3$};
\node[below] at (p4) {$4$};
\node[right] at (3.08,1.8) {$5$};
\node[left] at (0.92,1.8) {$0$};
\node at (2.24,1.52) {$6$};
\begin{scope}[shift={(9.4,1.6)},scale=0.94]
\foreach \p in {0,1,2,3,4,5,6}
{
\coordinate (v\p) at ({90-\p*51.4286}:3.2);
\coordinate (r\p) at ({75-\p*51.4286}:2.5);
\coordinate (l\p) at ({105-\p*51.4286}:2.5);
\coordinate (i\p) at ({218.5714-\p*51.4286}:1.85);
\draw (v\p)--(r\p);
\draw (v\p)--(l\p);
\draw (v\p)--(i\p);
}
\draw (r1)--(l2)--(i4)--(r1);
\draw (r2)--(l3)--(i5)--(r2);
\draw (r3)--(l4)--(i6)--(r3);
\draw (r4)--(l5)--(i0)--(r4);
\draw (r5)--(l6)--(i1)--(r5);
\draw (r6)--(l0)--(i2)--(r6);
\draw (r0)--(l1)--(i3)--(r0);
\foreach \p in {0,1,2,3,4,5,6}
{
\draw[fill=black] (v\p) circle (2.6pt);
\draw[fill=white] (r\p) circle (2.6pt);
\draw[fill=white] (l\p) circle (2.6pt);
\draw[fill=white] (i\p) circle (2.6pt);
\node at ({90-\p*51.4286}:3.55) {$\p$};
}
\draw[fill=black] (r0) circle (2.6pt);
\draw[fill=black] (l0) circle (2.6pt);
\draw[fill=black] (i0) circle (2.6pt);
\end{scope}
\end{tikzpicture}
\caption{The Fano plane with the lines $\{s+1,s+2,s+4\}$ modulo $7$, and its corona. The outer vertices are the seven points. Every
line has become a triangle, and each of its three vertices is joined to one point of the line. The black vertices, all
points and the three neighbors of the point $0$, form an accurate dominating set with $10$ elements. No accurate dominating set
has fewer elements.}\label{fig:fano}
\end{figure}

The second result is about another kind of corona. Let $\FF=\{F_v:v\in V_G\}$ be a family of nonempty graphs. The graph $G\circ\FF$
consists of $G$ and disjoint copies of all graphs $F_v$, where every vertex $v$ of $G$ is joined to all vertices of the copy of $F_v$. A
vertex of a graph is \emph{universal} if it is adjacent to all other vertices. If some $F_v$ has no universal vertex, then
$\ga(G\circ\FF)=|V_G|$ \cite[Theorem 7]{CHT}. For the other case the authors ask in \cite[Problem 13]{CHT} for a formula that depends
only on the family $\FF$. In Section~\ref{sec:formula} we define a number $m(F)$ for every graph $F$ with a universal vertex, and prove
the following.

\begin{theorem}\label{thm:formula}
Let $G$ be a graph with at least two vertices, and let every $F_v$ have a universal vertex. Then
$\ga(G\circ\FF)=|V_G|-1+\min_{v\in V_G}m(F_v)$.
\end{theorem}

The number $m(F)$ is defined by a minimum over sets of vertices of $F$. This can hardly be avoided, because computing
$\ga(G\circ\FF)$ is NP-hard even if $G$ has only two vertices.

The first version of this paper was made public on 25 December 2026. Two days later a preprint of He \cite{He} appeared, which treats the
three problems at the end of \cite{CHT}. It also contains a formula for the coronas and a criterion for equality on the right of
\eqref{eq:bounds}, and it also uses projective planes to show that the difference can be of the order $\sqrt{|V_G|}$.

\section{The corona of a configuration}\label{sec:corona}

From now on let a symmetric configuration $n_k$ with $k\ge2$ be given. Let $V$ be its set of points, let $G$ and $\PP$ be the graph and
the partitions that belong to it, and let $H=G\circ\PP$. A \emph{flag} is a pair $(v,l)$ of a point $v$ and a line $l$ through $v$. There
are $nk$ flags. We write $v$ for the vertex $(v,1)$ of $H$ and $(v,l)$ for the vertex $(v,l\setminus\{v\})$. So the vertices of $H$ are
the points and the flags. We say that $(v,l)$ is a flag \emph{at} the point $v$ and a flag \emph{on} the line $l$.

\begin{lemma}\label{lem:structure}
\textup{(i)} The neighbors of a point $v$ in $H$ are the $k$ flags at $v$. The neighbors of a flag $(v,l)$ are the point $v$ and the
other $k-1$ flags on $l$.

\textup{(ii)} Let $Y$ be a set of points and $\Phi$ a set of flags. The set $Y\cup\Phi$ is dominating in $H$ if and only if
\begin{itemize}
\item[(D1)] there is a flag in $\Phi$ at every point outside $Y$, and
\item[(D2)] every line without a flag in $\Phi$ is contained in $Y$.
\end{itemize}
\end{lemma}

\begin{proof}
(i) The neighbors of the point $v$ are clear from the definition. Two flags $(v,l)$ and $(u,l')$ are adjacent if and only if $u$ and $v$
are different points, $u\in l$ and $v\in l'$. Then both points are on both lines, and so $l=l'$. Conversely, two different flags on
the same line are adjacent.

(ii) By (i) a point is dominated by $Y\cup\Phi$ if and only if it is in $Y$ or there is a flag in $\Phi$ at this point. A flag $(v,l)$ is
dominated if and only if $v\in Y$ or there is a flag in $\Phi$ on $l$. This holds for all flags on $l$ if and only if there is a flag in
$\Phi$ on $l$ or all points of $l$ are in $Y$.
\end{proof}

So $H$ consists of $n$ complete graphs with $k$ vertices, one for every line, and of the $n$ points, which are joined to their flags. All
vertices have degree $k$, and $|V_H|=n(k+1)$.

\section{Proof of Theorem~\ref{thm:main}}\label{sec:proof}

All points together with the $k$ flags at one point form an accurate dominating set by (F1). It has $n+k$ elements. For the lower
bound let $D=Y\cup\Phi$ be a dominating set with $|D|\le n+k-1$, where $Y$ is a set of points and $\Phi$ a set of flags. We shall find
a dominating set $D'$ with $D'\cap D=\emptyset$ and $|D'|\le|D|$. Since
\[
  |V_H|-2|D|\ \ge\ n(k+1)-2(n+k-1)\ =\ (n-2)(k-1)\ \ge\ 0,
\]
it follows from (F2) that $D$ is not accurate, and this proves the theorem.

Let $X=V\setminus Y$. For a point $p$ let $\varphi(p)$ be the number of flags in $\Phi$ at $p$, and for a line $l$ let $\varphi(l)$ be the
number of flags in $\Phi$ on $l$. By (D1) we have $\varphi(p)\ge1$ for all $p\in X$. Hence $|\Phi|\ge|X|$ and $|D|\ge n$. Let $e=|D|-n$.
Then $0\le e\le k-1$ and $|\Phi|=|X|+e$, and counting the flags in $\Phi$ by their points gives
\begin{equation}\label{eq:excess}
  \sum_{p\in X}\bigl(\varphi(p)-1\bigr)+\sum_{p\in Y}\varphi(p)=e .
\end{equation}
No term in these sums is negative. In particular $\varphi(p)\le e\le k-1$ for all $p\in Y$.

\begin{lemma}\label{lem:matching}
There is a set $M$ of flags outside $\Phi$ with $|M|\ge n-e/(k-1)$ such that no two flags in $M$ have the same point or the same line.
\end{lemma}

\begin{proof}
Let $B$ be the bipartite graph whose vertices are the points and the lines and whose edges are the flags outside $\Phi$: the flag $(p,l)$
joins $p$ and $l$. We look for a matching in $B$. Give the edge $(p,l)$ the weight $1/k$ if $p\in Y$, and the weight $1/(k-1)$ if
$p\in X$. We claim that the weights of the edges at any vertex of $B$ add up to at most $1$. A point in $Y$ has at most $k$ edges of weight
$1/k$. A point in $X$ has at most $k-1$ edges by (D1). A line $l$ with $\varphi(l)\ge1$ has at most $k-1$ edges, and none of them has a
weight above $1/(k-1)$. A line $l$ with $\varphi(l)=0$ is contained in $Y$ by (D2), so it has $k$ edges of weight $1/k$. This proves the
claim.

By K\H{o}nig's theorem \cite[Section 2.1]{Diestel} there are a matching $M$ in $B$ and a set $C$ of $|M|$ vertices of $B$ such that every
edge has an end in $C$. By the claim, the sum of all weights is at most $|C|=|M|$. If we add the weights point by point, we get
\[
  \sum_{p\in X}\frac{k-\varphi(p)}{k-1}+\sum_{p\in Y}\frac{k-\varphi(p)}{k}
  \ =\ n-\sum_{p\in X}\frac{\varphi(p)-1}{k-1}-\sum_{p\in Y}\frac{\varphi(p)}{k}\ \ge\ n-\frac e{k-1}
\]
for this sum, where the last step is \eqref{eq:excess}.
\end{proof}

Since $e\le k-1$, the set $M$ has $n$ or $n-1$ elements. We distinguish three cases.

\emph{Case 1: $|M|=n$.} Then $M$ contains a flag at every point and a flag on every line. So $D'=M$ satisfies (D1) and (D2). It is disjoint
from $D$ and has $n\le|D|$ elements.

\emph{Case 2: $|M|=n-1$, and on the line $l$ without a flag in $M$ there is a flag $f$ outside $\Phi$.} Here $e=k-1$, because otherwise
Lemma~\ref{lem:matching} gives $|M|=n$. Let $p$ be the point without a flag in $M$. If $p\in X$, let $g=p$. If $p\in Y$, let $g$ be a flag at
$p$ outside $\Phi$, which exists because $\varphi(p)\le k-1$. Now let $D'=M\cup\{f,g\}$. There is a flag in $D'$ on every line and at every
point different from $p$, and $p$ is in $D'$ or has a flag in $D'$. So $D'$ is dominating. It is disjoint from $D$ and has at most
$n+1\le n+e=|D|$ elements.

\emph{Case 3: $|M|=n-1$, and all $k$ flags on the line $l$ without a flag in $M$ belong to $\Phi$.} Again $e=k-1$. Let $T$ be the set of the
lines without a flag in $\Phi$. Each of the $n-1-|T|$ lines that are not in $T$ and different from $l$ has a flag in $\Phi$. So
\[
  |X|+k-1\ =\ |\Phi|\ \ge\ k+(n-1-|T|),\qquad\text{that is,}\qquad |T|\ \ge\ n-|X|\ =\ |Y|.
\]
By (D2) all lines in $T$ are contained in $Y$. So the $k|T|$ flags on these lines are among the $k|Y|$ flags at the points of $Y$. It
follows that $|T|=|Y|$ and that all lines through points of $Y$ belong to $T$. The flags at the points of $Y$ are therefore the edges of a
$k$-regular bipartite graph with the two sides $Y$ and $T$. Such a graph has a perfect matching \cite[Section 2.1]{Diestel}. This is a set
$M_1$ of $|Y|$ flags that contains one flag at every point of $Y$ and one flag on every line in $T$. Let $D'=X\cup M_1$. This set has
$|X|+|Y|=n$ elements. It is disjoint from $D$, because there are no flags in $\Phi$ on the lines in $T$. Condition (D1) holds, because the
points outside $X$ are those in $Y$. A line without a flag in $M_1$ is not in $T$. So it contains no point of $Y$ and is contained in $X$,
which is condition (D2). (If $Y$ is empty, then $T$ and $M_1$ are empty too, and $D'$ consists of all points.)

This completes the proof of Theorem~\ref{thm:main}.\qed

\section{The size of the difference}\label{sec:size}

\begin{proof}[Proof of Corollary~\ref{cor:answer}]
Let the points be the residue classes modulo $n$, and let the lines be the sets $l_s=\{s+2^i:0\le i\le k-1\}$ for $s\in\ZZ_n$. For
$0\le i,j\le k-1$ and $i\ne j$ the numbers $2^i-2^j$ are different for different pairs $(i,j)$, and their absolute values are at most
$2^{k-1}-1$. So two of them differ by at most $2^k-2<n$, and they are different from each other and from $0$ modulo $n$ as well. Hence every
$l_s$ has $k$ elements, and a point $p$ is on the $k$ lines $l_s$ with $s=p-2^j$. If two different points are both on $l_s$, then their
difference $2^i-2^j$ determines $i$ and $j$, and thus $s$. So two points are on at most one line, and we have a symmetric configuration $n_k$.
The claim follows from Theorem~\ref{thm:main}.
\end{proof}

Here $\PP(v)$ consists of the sets $\{v+2^i-2^j:i\ne j\}$ for $j=0,\dots,k-1$. For $k=3$ and $n=7$ this is the Fano plane in
Figure~\ref{fig:fano}.

\begin{proof}[Proof of Corollary~\ref{cor:size}]
(a) Let $G$ have $n$ vertices and let $d=\ga(G\circ\PP)-n\ge1$. By \eqref{eq:bounds} every $\PP(v)$ has at least $d$ parts, and every part has
at least $d-1$ elements. So every vertex of $G$ has at least $d(d-1)$ neighbors, and $n\ge d^2-d+1$. This means $(2d-1)^2\le4n-3$, which is
the bound. For $n=q^2+q+1$ we have $4n-3=(2q+1)^2$, and the bound is $q+1$. By Theorem~\ref{thm:main} it is attained by a projective plane of
order $q$.

(b) By a theorem of Singer \cite{Singer} there are $q+1$ integers between $0$ and $q^2+q$ whose differences represent every nonzero residue
class modulo $q^2+q+1$ exactly once. In particular these differences are different integers, and the largest one is at most $q^2+q$. As in
the proof of Corollary~\ref{cor:answer}, the translates of this set modulo $n$ are the lines of a symmetric configuration $n_{q+1}$ for every
$n\ge2(q^2+q)+1$. Now apply Theorem~\ref{thm:main}.
\end{proof}

For $2\le n\le21$ the number $f(n)$ is equal to the integer part of the bound in Corollary~\ref{cor:size}(a). This part is $1$ for $n=2$, where
the graph $K_2$ gives a path with $4$ vertices and the value $3$. It is $2$, $3$, $4$ and $5$ for $3\le n\le6$, $7\le n\le12$, $13\le n\le20$ and
$n=21$. In the same way as above, the translates of $\{0,1\}$, $\{0,1,3\}$ and $\{0,1,4,6\}$ modulo $n$ are symmetric configurations for the
first three ranges, and for $n=21$ there is the plane of order $4$.

\section{Coronas with a graph at every vertex}\label{sec:formula}

Let $F$ be a graph with a universal vertex. Let $F^+$ be the graph that consists of $F$ and one more vertex, which is joined to all vertices
of $F$. Let $m(F)$ be the smallest size of a nonempty set $D$ of vertices of $F^+$ with the following property:
\begin{equation}\label{eq:property}
  \text{every dominating set of $F^+$ that is disjoint from $D$ has more than $|D|$ elements.}
\end{equation}
The set of all vertices of $F^+$ has this property, so $m(F)\le|V_F|+1$. A universal vertex of $F^+$ is a dominating set with one element. So a
set $D$ with property \eqref{eq:property} contains all universal vertices of $F^+$. These are the new vertex and the $u\ge1$ universal
vertices of $F$. In particular $D$ is dominating, and $m(F)\ge u+1\ge2$. If we write $D$ as the set of all universal vertices and a set $A$ of
other vertices, the definition becomes
\begin{equation}\label{eq:m}
  m(F)=u+1+\min_A|A| .
\end{equation}
Here $A$ runs through those sets of non-universal vertices of $F$ for which $F$ has no dominating set with at most $u+1+|A|$ elements
that avoids $A$ and all universal vertices.

\begin{proof}[Proof of Theorem~\ref{thm:formula}]
Let $n=|V_G|\ge2$ and $m=\min_vm(F_v)$. For $v\in V_G$ let $H_v$ be the subgraph of $G\circ\FF$ that is spanned by $v$ and the copy of $F_v$. It
is a copy of $F_v^+$. For a set $D$ of vertices of $G\circ\FF$ let $D_v$ be the part of $D$ in $H_v$. The vertices in the copy of $F_v$ have
no neighbors outside $H_v$, and they are all adjacent to $v$. Hence $D$ is dominating in $G\circ\FF$ if and only if every $D_v$ is dominating in
$H_v$.

Choose $v$ with $m(F_v)=m$, let $D_v$ be a set with $m$ elements and property \eqref{eq:property} in $H_v$, and let $D_w=\{w\}$ for all other
vertices $w$ of $G$. Together these sets form a dominating set $D$ with $n-1+m$ elements. A dominating set of $G\circ\FF$ that is disjoint
from $D$ has more than $m$ elements in $H_v$ and at least one element in every other $H_w$, so it has more than $|D|$ elements. Hence $D$ is
accurate, and $\ga(G\circ\FF)\le n-1+m$.

Now let $D$ be a dominating set with $|D|\le n-2+m$. Every $D_v$ has at least one element, so $|D_v|\le m-1<m(F_v)$ for all $v$. By the
definition of $m(F_v)$ there is a dominating set of $H_v$ that is disjoint from $D_v$ and has at most $|D_v|$ elements. Together these sets form a
dominating set of $G\circ\FF$ that is disjoint from $D$ and has at most $|D|$ elements. Every $H_v$ has $|V_{F_v}|+1\ge m(F_v)\ge m$
vertices, so $G\circ\FF$ has at least $nm$ vertices, and $nm-2|D|\ge nm-2(n-2+m)=(n-2)(m-2)\ge0$. By (F2) the set $D$ is not accurate.
\end{proof}

If $G$ has only one vertex $v$, then $G\circ\FF=F_v^+$. A dominating set $D$ of a graph with $h$ vertices is accurate if and only if $2|D|>h$ or
every dominating set that is disjoint from $D$ has more than $|D|$ elements. Hence $\ga(F^+)=\min\{m(F),\lfloor h/2\rfloor+1\}$ with
$h=|V_F|+1$.

If $x$ is a vertex of $F$ with the smallest degree $\delta(F)$, then the closed neighborhood of $x$ in $F^+$ has property \eqref{eq:property}. So
we have
\begin{equation}\label{eq:mbounds}
  u+1\ \le\ m(F)\ \le\ \delta(F)+2 .
\end{equation}
For a complete graph $F$ both bounds are equal to $|V_F|+1$. If $F$ is not complete, then by \eqref{eq:m} we have $m(F)=u+1$ if and only if the
graph that remains when the universal vertices are deleted from $F$ has no dominating set with at most $u+1$ elements.

An example shows how the minimum in \eqref{eq:m} works. Let $F$ have the vertices $z,c,a_1,a_2,a_3,b_1,b_2$. The vertex $z$ is adjacent to all
others, and the other edges are $ca_1$, $ca_2$, $ca_3$ and $b_1b_2$. Then $z$ is the only universal vertex, and $u+1=2$. The set $\{c,b_1\}$ is
dominating and has two elements, so $A=\emptyset$ is not allowed in \eqref{eq:m}. But $A=\{c\}$ is allowed: a dominating set that avoids $z$
and $c$ contains $a_1$, $a_2$, $a_3$ and one of $b_1$ and $b_2$, which are $4$ elements, and $u+1+|A|=3$. Thus $m(F)=3$, while the bounds in
\eqref{eq:mbounds} are $2$ and $4$. If all $F_v$ are copies of this graph and $G$ has at least two vertices, then $\ga(G\circ\FF)=|V_G|+2$.

The formula depends only on the family $\FF$, as the problem asks, but it contains a minimum over sets of vertices. We do not expect a formula that
can be evaluated quickly. Let $Q$ be a nonempty graph without universal vertices, let $s\ge1$, and let $F$ consist of $Q$ and $s$ further vertices
that are adjacent to all other vertices. Then $u=s$, and as we saw, $m(F)=s+1$ if and only if $Q$ has no dominating set with at most $s+1$
elements. To decide whether a graph has a dominating set of a given size is NP-complete \cite[p.~190]{GJ}. So computing $m(F)$ is NP-hard, and by
Theorem~\ref{thm:formula} the same is true for $\ga(G\circ\FF)$, even if $G$ has only two vertices.

\section{Open questions}\label{sec:open}

For which $n$ is $f(n)$ equal to the integer part of $\frac12(1+\sqrt{4n-3})$, and does $f(n)/\sqrt n$ converge to $1$? The first open case is
$n=22$. The bound allows the difference $5$, but there is no symmetric configuration $22_5$ \cite[arXiv version, Theorem 5.4]{DFGMP}, and we only know that
$f(22)$ is $4$ or $5$.

Problem 14 in \cite{CHT} asks for all pairs $(G,\PP)$ with equality on the right side of \eqref{eq:bounds}. By Theorem~\ref{thm:main} all
symmetric configurations give such pairs, but there are others. Let $G$ be the complete graph on the residue classes modulo $7$, and let
$\PP(v)$ consist of $\{v+1,v+2\}$, $\{v+3,v+5\}$ and $\{v+4,v+6\}$. A complete search by program shows that the accurate domination number of this
P-corona is $10=7+3$ too. The graph has girth $6$. So it is not the corona of a configuration, since for $k=3$ such a corona contains triangles.

\section{Programs}\label{sec:programs}

Two Python programs accompany this paper as ancillary files. They need no other packages and run for less than a minute each. The proofs do not
use them. Only the statement about the example in Section~\ref{sec:open} depends on a computation.

The program \file{verify.py} builds P-coronas from the definition. For the Fano plane it lists all $25176$ dominating sets with at most $9$
vertices and finds for each of them a disjoint dominating set that is not larger. It does the same for the configuration $8_3$ and for the
example in Section~\ref{sec:open}. For other planes and configurations it carries out the proof in Section~\ref{sec:proof} step by step for random
dominating sets. Finally it compares Theorem~\ref{thm:formula} with a search through all sets of vertices for $376$ small coronas. The program
\file{second\_check.py} shares no code with the first one and tests the same statements with other methods. It also checks the configurations that are used
in Section~\ref{sec:size}.

\subsection*{Acknowledgments}
The proofs, the programs and the text were made with generative AI tools under the author's direction. The author takes
full responsibility for the contents.

\end{document}